\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{0D5A69}
\definecolor{accent}{HTML}{9D401C}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{EDF5F5}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Observation and Reconstruction of Mathematical Structures: Common Answers, Query Costs and Local Projections},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v54},
pdfkeywords={decision trees, adaptive search, adversarial errors, local projections, inverse problems, continuous selection},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/observation/v54/}
\newcommand{\ed}{https://liyc-math.github.io/observation/r000001-1e069c2d6bba}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}

\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Observation and Reconstruction of Mathematical Structures: Common Answers, Query Costs and Local Projections}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Observation and Reconstruction}{start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Observation and Reconstruction\\of Mathematical Structures\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}Common Answers, Query Costs and Local Projections\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
How much must an observer learn to give a correct answer? This survey of \emph{Observation and Reconstruction of Mathematical Structures} begins with a stopping rule. All objects consistent with a record must admit a common answer. We show how this rule leads to different costs for fixed and adaptive observations. For a class of tests with unequal prices, we derive the exact cost of adding marked erasures to a substitution budget. When the distinguishing sets are disjoint and their cheapest representatives jointly identify the object, each erasure adds the largest representative price to the adaptive cost and the sum of the prices to the fixed cost. We then study the reconstruction of a line from projections onto triples of coordinates. Even when the required distance grows at the same leading rate, the optimal mean number of readings per pair can tend to different limits. A final group of inverse problems asks what pairwise costs, local transport optima and finite tests of continuous feasibility can reveal about a whole family.
\end{abstract}

\sub{Three objects, one question}
A box contains one of three stones, red, blue or green. A question names a color and asks whether the stone has that color. A truthful yes certifies the color. A no leaves two possibilities. Thus a certificate can cost one question even though identification in the worst case costs two.

Suppose instead that the observer may report a list of two colors containing the true one. A negative answer now completes the task. A positive answer does too. Even before asking, every pair of possible stones has an acceptable list in common. The three together do not.

\key{The cost of an observation depends on the decision it must support. The smallest family that prevents a common decision can be larger than a pair.}

The same distinction arises when a projection leaves several subspaces possible, or when several probability measures have to share a single estimate. What matters in each case is the set of answers that remain valid for every possibility.

{\smalltype\color{slate}\textbf{Keywords}\enspace Decision trees, adversarial errors, local projections, Wasserstein radius, continuous selection.}

\foot{\textbf{Research survey}\enspace Based on the \href{\site}{nine-volume preprint, version 54} \cite{O}. The \pg{map}{reading paths} lead to the main results. The \pg{atlas}{source guide} locates the arguments in the 2,261-page complete edition.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{How much must a record tell us?}{01\quad PROBLEMS AND READING PATHS}
A local observation often suppresses exactly the information that would make two readings easy to combine. A projected line forgets the scale of its generator. An orbit forgets the coordinate frame. A transport optimum can forget which coupling attained it. In each example there may be many ways to explain one reading and no way to use the explanations together.

The program has two directions. Starting with the permitted observations, seek the least price of a reliable decision. Starting with the prices or the observed local structures, ask how much of the original system can be recovered. The second problem persists even when every reported number is exact.

One aim is to identify which features of an observation system determine its cost. For full-support lines, a graph cut gives the answer for pair readings. Once supports can shrink, every small support has to pass a partition test. The change in the test explains why the geometry of the query set enters even a noiseless problem.

\sub{Four routes through the paper}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.224\linewidth}YY@{}}
\toprule
\textbf{Question}&\textbf{First calculation}&\textbf{Where it leads}\\\midrule
\pg{stop}{When can we stop?}&One answer for a whole fiber, pp.~3--4&Five readings of a function with one false report, \atp{sample}\\
\pg{price}{What does feedback buy?}&Disjoint tests, prices and marked losses, pp.~6--7&A finite formula for the leading cost and a price problem, pp.~8--9\\
\pg{orbits}{Do windows fit together?}&Unnamed colors and nonzero coordinates, pp.~10--11&Changing supports, a sharp threshold and list search, pp.~12--15\\
\pg{metric}{What can local optima hide?}&Metric menus and inverse costs, pp.~16--17&Transport and continuous selections, pp.~18--19\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Two useful comparisons}
The proof on \atp{erase} combines the weighted argument of \bk{429}{\S73} with an erasure strategy. For a specified class the extra adaptive price of $u$ erasures is $u$ times the most expensive of the cheapest representatives. A fixed design pays $u$ times their sum.

The calculation on \atp{inverse} holds all pair prices fixed while the cost of deciding among three alternatives varies over a half-open interval. A price observed at a single reserve vector can be misleading evidence about the menu that generated it.

\foot{\textbf{Sources and limits}\enspace Numbers such as 117.4 and P5 refer to \cite{O}. The weighted-erasure formula is derived here. The open problems on \atp{problems} are stated relative to this edition.}

\head{stop}{When may the observer stop?}{02\quad THE COMMON ANSWER CRITERION}
Let $X$ be a set of possible objects. For each $x$ let $A_x\subseteq Z$ be the outputs accepted when $x$ is true. A transcript $r$ records the questions actually used and the replies received. Its fiber $F(r)$ consists of all objects that could have produced it under the stated rules, including any allowed errors.

\key{\textbf{Stopping criterion.} At a reachable transcript, an unrestricted observer may stop with a guaranteed answer exactly when $\bigcap_{x\in F(r)}A_x$ is nonempty.}

Indeed, the same transcript must trigger the same decision for every possible truth. Conversely any member of the intersection works. For a target $T$ with $A_x=\{T(x)\}$ this asks whether $T$ is constant on the fiber. The test makes no demand that $x$ itself be unique. A decoder required to be continuous has a further obligation on \atp{select}.

\sub{The smallest reason for failure}
For finite $X$, call an inclusion-minimal set $C$ with $\bigcap_{x\in C} A_x=\varnothing$ a conflict. Assume each $A_x$ is nonempty. In the noiseless setting a fixed collection $J$ of tests $f_j$ succeeds just when
\[
 \text{for each conflict }C\text{ there is }j\in J
                 \text{ with }|f_j(C)|\ge2 .
\]
If a conflict survives every test intact, all its members give the same replies. Conversely a bad fiber contains a minimal conflict by finiteness. With prices $c_j$ this makes the fixed problem a covering problem. An adaptive strategy can choose the next test after seeing which conflicts survived the last reply.

For an infinite family, failure may have no finite witness. For $A_i=[i,\infty)\subset\mathbb R$, $i\ge1$, every finite intersection contains its largest left endpoint and the total intersection is empty. Closed subsets of one compact answer space would preclude this example by the finite intersection property.

\foot{\textbf{Starting points}\enspace \bk{100}{\S5, pp.~100--101}, \bk{1908}{\S271.1} and \bk{1911}{\S271.2}. The two-color list on the opening page has one three-object conflict, even though no pair conflicts.}

\head{realize}{What can a linear window encode?}{03\quad FROM A RECORD TO A TEST SYSTEM}
For a known vector space $V$ of finite dimension, take linear readings $a_j(x)$ and request one scalar $t(x)$, with $a_j,t\in V^*$. A fixed reading set $J$ works precisely when
\[
 \bigcap_{j\in J}\ker a_j\subseteq\ker t
 \quad\Longleftrightarrow\quad t\in\operatorname{span}\{a_j:j\in J\}.
\]
The first condition compares two possible inputs. The second follows by taking annihilators. Even an adaptive procedure must pay for readings whose span contains $t$ on the path where every answer is zero. Otherwise a vector in the intersection on the left gives the same path as zero and a different target.

\sub{A change in what is unknown}
Now let the hidden object be a subspace $C\le\mathbb F_q^n$. A query on a coordinate set $W$ returns the whole image $\pi_W(C)$. A history specifies some such images in advance. To see how a bit can be stored, take a systematic generator
\[
 G_b=\begin{pmatrix}1&0&1\\0&1&b\end{pmatrix},\qquad b\in\{0,1\}.
\]
The first two coordinates always give the full plane. The last two do too. On coordinates one and three the image is the diagonal for $b=0$ and the full plane for $b=1$. Two full local projections can thus hide a distinction that a third one reads exactly.

\sub{How far can this go?}
Over any finite field, \bk{1969}{Theorem 275.14} realizes every finite deterministic test system by an initial record and a designated menu of windows. Each object corresponds to one compatible subspace. Each test is realized by one projection, up to a relabeling of its replies. Hence certificate costs, fixed costs and optimal adaptive costs, both worst-case and under any prior, are preserved. Admitting other windows can change the problem.

For every fixed finite field and fixed rank $k\ge2$, deciding whether unit-cost adaptive identification fits a given budget is NP-complete even when a complete list of candidates of polynomial size is supplied. The offered windows can be pairwise disjoint, each of width $k+1$ with only two possible replies \bk{363}{(Theorems 67.13} and \bk{366}{67.14)}.

\foot{\textbf{Models}\enspace \bk{130}{\S10, linear targets}, \bk{1961}{\S275, realization} and \bk{366}{\S67, budget decision}. The two matrices here illustrate a single visible bit. The complexity statement uses a separate reduction.}

\head{sample}{Five samples and one false report}{04\quad A CONTINUOUS INPUT}
Let $f:[0,1]\to\mathbb R$ be $L$-Lipschitz, $L>0$. The observer can sample five times, with repetitions, and must estimate the entire function in the uniform norm. One reply may be arbitrary. First assume the other four are exact.

\sub{Why a fixed list costs half the slope}
At least one endpoint has at most two samples at distance strictly less than $1/2$. Otherwise six samples would be needed. At that endpoint $a$, compare
\[
 f_\pm(t)=\pm L\max\{0,1/2-|t-a|\}.
\]
The lists differ at most twice. Splitting these disagreements between the two hypotheses gives a record consistent with both. Their values at $a$ differ by $L$, so one error is at least $L/2$. Repeated samples at the midpoint and a majority vote attain this bound.

\sub{What the fifth call is for}
Read $1/4$ twice. If the values agree, keep the common value. If they differ, spend one more call there and keep the majority. Read $3/4$ the same way. Only one of the two sites can require a third call. Returning the value at the nearer site incurs at most $L/4$.
\begin{center}
\begin{tikzpicture}[x=9.7cm,y=1cm]
\draw[slate] (0,0)--(1,0);
\foreach \x/\s in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}{\draw[slate](\x,.06)--(\x,-.06) node[below,scale=.85]{$\s$};}
\foreach \x in {.25,.75}{\fill[accent](\x,0)circle(2.5pt);}
\draw[blue,{Stealth}-{Stealth}] (0,.19)--node[above,font=\small]{$1/4$}(.25,.19);
\draw[blue,{Stealth}-{Stealth}] (.75,.19)--node[above,font=\small]{$1/4$}(1,.19);
\end{tikzpicture}
\end{center}
The matching adaptive lower bound follows from \bk{127}{Theorem 10.1}. A bad report chosen after seeing the sampling location must still leave an admissible function for the entire transcript.

With honest error at most $\delta$, the fixed optimum is $\delta+L/2$. For $0\le\delta<L/2$ put $h=1/4-\delta/(2L)$. Sample first at $h$ and then at $1-h$, stopping at each as soon as two readings differ by at most $2\delta$. Spend any unused call at $1/2$. The midpoint of the pointwise upper and lower envelopes of all feasible functions has error at most $3\delta/2+L/4$ by the \bk{128}{five-call argument}. At $\delta\ge L/2$ the lower bound rules out any strict improvement.

\foot{\textbf{Sampling}\enspace \bk{124}{\S9, pp.~124--126} and \bk{127}{\S10, pp.~127--130}. For a general budget, \bk{129}{Theorem 10.2} also tests whether the optimal error is attained.}

\head{price}{Why test the expensive coordinate first?}{05\quad WEIGHTED FEEDBACK}
Let $X$ and the menu of tests $f_j$ be finite. A call of type $j$ costs $c_j>0$, including repeats. At most $e$ replies are false over the whole experiment. We seek exact identification. Denote the minimum fixed price by $F_e$ and the minimum worst price of a deterministic adaptive strategy by $Q_e$.

\sub{A reference object and its alternatives}
Suppose $x_0$ has alternatives $x_1,\ldots,x_r$, $r\ge1$, whose sets
\[
 E_i=\{j:f_j(x_i)\ne f_j(x_0)\}
\]
are nonempty and pairwise disjoint. Select a cheapest test from each $E_i$ so that their joint reading is injective on all of $X$. This last condition is an assumption. Relabel the alternatives so the selected tests have prices $w_1\ge\cdots\ge w_r$. Put $W=\sum_iw_i$ and $B=\max_i(w_i-\sum_{j>i}w_j)$. The exact prices in \bk{429}{(73.3)} are
\[
 F_e=(2e+1)W,\qquad Q_e=(e+1)W+eB.
\]
For a fixed design, any two truthful strings must differ in at least $2e+1$ places. Otherwise splitting the differing positions gives a common corrupt string. This forces $2e+1$ calls from each $E_i$. Repeating the chosen representatives suffices.

\sub{Spending the remaining budget}
With $b$ errors left, repeat the current representative until one answer occurs $b+1$ times. It is true. If $\ell_i$ replies differed from it, reduce $b$ by $\ell_i$ and continue. The number of calls at that stage is $e+1-\sum_{j<i}\ell_j+\ell_i$. Thus the total price is
\[
 (e+1)W+\sum_i\ell_i\Big(w_i-\sum_{j>i}w_j\Big)
 \le (e+1)W+eB .
\]
Each false report costs another reading here but also removes a possible error from every later stage. The lower bound must allow the observer to interleave all the tests.

\foot{\textbf{Reference}\enspace \bk{428}{(73.1)} and \bk{429}{(73.3)--(73.4)}. For the classical unit-cost independent-coordinate case see Dhagat, G\'acs and Winkler \cite{DGW}.}

\head{erase}{What does a marked loss cost?}{06\quad AN EXACT FINITE PRICE}
Keep the assumptions of \atp{price}. In addition to the $e$ substitutions, allow $u$ replies to be replaced by a recognizable erasure mark. The two budgets are separate nonnegative integers. Every call is paid for in full.

\key{\textbf{Proposition A.} The optimal fixed and adaptive prices are
\[
 F_{e,u}=(2e+u+1)W,\qquad Q_{e,u}=(e+1)W+eB+uw_1.
\]}

\textbf{Proof.} The fixed distance threshold rises by $u$, since that many of the disagreements can be erased before the others are divided between the two hypotheses. Repeating each erased call in the adaptive algorithm adds at most $uw_1$.

For the reverse inequality, simulate any proposed tree by erasing its first $u$ calls belonging to $E_1$, regardless of their positions. Contract these prescribed moves. In the resulting substitution-only tree follow the truthful path of $x_0$. Each $E_i$ must reach $e+1$ calls or $x_i$ could still imitate the path. Let $\pi$ order the sets by the first time they reach that count, and put $a_i=w_{\pi(i)}$.

Fix $i$. Just before the $(e+1)$st call in $E_{\pi(i)}$, the alternative $x_{\pi(i)}$ has spent all $e$ errors and $x_0$ has spent none. Answer the next $e$ calls in this set as $x_{\pi(i)}$ and all other calls as $x_0$. Both objects remain possible until one more call in the set, bringing its total to at least $2e+1$. Earlier sets already have $e+1$ calls each. Each later set needs at least one call somewhere on this branch, since otherwise its alternative incurs exactly the same errors as $x_0$. The price before restoring erasures is at least
\[
 (e+1)W+e\Big(a_i-\sum_{j>i}a_j\Big)
\]
for each $i$ on its corresponding branch. The maximum coefficient is minimized in decreasing order. Indeed swapping adjacent $a<b$ with remaining sum $S$ replaces $b-S$ by $\max(b-a-S,a-S)\le b-S$ for that pair. Each such branch contains a nonerased call in $E_1$. Restoring the prescribed erasures therefore adds at least $uw_1$. \hfill$\square$

\sub{Three independent bits}
Let the calls read individual bits at prices $5,3,2$. Take $x_0=000$ and the three single-bit changes as alternatives. Here $W=10$ and $B=\max(0,1,2)=2$. With one substitution the optimal prices are $22$ adaptively and $30$ for a fixed list. One additional erasure raises these prices to $27$ and $40$.

\foot{\textbf{Deduction}\enspace The argument extends the weighted proof on \bk{430}{pp.~430--431} to marked erasures. The conclusion uses a common substitution budget across all tests. Erasures are recognizable and are charged at the full price of the call.}

\head{slope}{The answer string that sets the price}{07\quad A FINITE FORMULA FOR SEARCH}
Take a fixed separating menu of $m$ unit-cost tests on a finite set $X$, $|X|\ge2$. Test $j$ takes values in a finite alphabet $Y_j$. Repetitions are allowed. We keep the budget of $e$ substitutions and set $u=0$. Choose a reply $z_j$ to every test and define
\[
 \Lambda=\max_{z\in\prod_jY_j}\ \max\left\{\sum_{x\in X}w_x:
 0\le w_x\le1,\quad\sum_{x:f_j(x)\ne z_j}w_x\le1\quad(\forall j)\right\}.
\]
By \bk{1203}{Theorem 117.4}, $(e+1)\Lambda-1\le Q_e\le e\Lambda+m$. Hence $Q_e/e\to\Lambda$. The number is rational because each inner problem has a rational polytope and the outer list is finite.

\sub{A proof of the lower estimate}
Fix a maximizing pair $(z,w)$. Start each candidate with $e+1$ tokens. A disagreement costs one token, down to zero. While possible, give reply $z_j$ to the test asked, losing at most one unit of weighted token mass per call. Stop this rule just before it would leave at most one survivor.

If it would leave none, the remaining mass is at most one. Otherwise let $r$ be the sole prospective survivor's token count \emph{before} the proposed reply. Every other live candidate has one and their total weight is at most one. Thus the mass is at most $r+1$. Reply henceforth as one of those other candidates. For another $r-1$ calls both that candidate and the one with $r$ tokens remain possible. At least $r$ further calls are therefore necessary. At most one unit of the initial mass remains uncharged, giving the lower estimate.

\sub{Why the upper bound has two steps}
A test chosen for one optimal weight vector may cease to be useful after a single reply. The proof on \bk{1205}{p.~1205} smooths the maximum over weight vectors by a quadratic penalty. A test chosen for the resulting unique maximizer decreases the potential by nearly one for every reply at large budgets. This gives the limiting rate. The general estimate \bk{1197}{(117.2)} then supplies the finite additive term $m$.

\key{With one equality test for each of $M$ objects, an all-negative string supports weight one on every object. It sets $\Lambda=M$ although no object gives that truthful string. A full identity query has slope two.}

\foot{\textbf{Exact comparison}\enspace \bk{1201}{(117.11)} gives $Me+M-1$ for singleton questions and $2e+1$ for the complete reading. For the optimization and proof see \bk{1203}{(117.13)--(117.15)}.}

\head{mix}{When mixed questions cost less}{08\quad UNEQUAL QUERY PRICES}
The formula on \atp{slope} charges one for each call. Now assume that a false reply still consumes one unit of the error budget, even when asking the question costs more. A change of price affects the observer and leaves the adversary's budget intact.

\sub{Four candidates}
The offers are four singleton tests priced $3,3,5,5$ and a complete reading priced $7$. A singleton asks whether a specified candidate is the true one. Under the singleton restriction \bk{1208}{Theorem 117.6} gives $11+14e$. Under the complete-reading restriction the price is $7(2e+1)$. Both have slope $14$.

For the combined menu, \bk{1209}{Proposition 117.6a} reduces the leading coefficient to
\[
             \min_{0\le t\le1}\max\{10+2t,14-3t\}=58/5 .
\]
Here $t$ measures the initial block of complete readings in units of $e+1$. It is not a fraction of the final number of calls. The two expressions come from different possible continuations of the same initial play.
\begin{center}
\begin{tikzpicture}[x=8.2cm,y=.56cm,font=\small]
\draw[->,slate] (0,-.2)--(0,4.7) node[above,anchor=west]{price per error};
\draw[->,slate] (-.02,0)--(1.09,0) node[right]{$t$};
\foreach \y/\lab in {0/10,1.6/{11.6},4/14}{\draw[slate] (-.01,\y)--(0,\y) node[left=3pt]{\lab};}
\draw[slate,dashed](0,1.6)--(.8,1.6)--(.8,0) node[below]{$4/5$};
\draw[blue] (0,0)--(1,2);\draw[accent](0,4)--(1,1);
\draw[accent,line width=1.6pt](0,4)--(.8,1.6);
\draw[blue,line width=1.6pt](.8,1.6)--(1,2);
\node[accent] at (.35,3.6){$14-3t$};\node[blue] at (.35,.24){$10+2t$};
\fill[ink](.8,1.6)circle(2pt);\node[below]at(1,0){$1$};
\end{tikzpicture}
\end{center}
The decreasing line determines the worst case up to the intersection and the increasing line thereafter. The optimum lies strictly inside the interval. Rounding the initial block has no effect on this limit.

\sub{The rationality problem}
With rational positive prices and at most three candidates, ordinary substitutions give a rational adaptive slope by \bk{1213}{Theorem 117.6b}. The four-candidate calculation exploits the special form of its menu. A finite formula for arbitrary prices would have to justify the reduction to finitely many competing continuations.

\foot{\textbf{Worked instance}\enspace \bk{1212}{p.~1212} and \bk{2242}{P2}. The intersection determines the limiting cost per error. Rounding and the continuation strategy still matter at a finite budget.}

\head{orbits}{How much overlap is enough?}{09\quad ORBITS AND STABILIZERS}
A local reading can identify a pattern while leaving its names undecided. Suppose a finite group $G$ acts on an alphabet. A query returns the orbit of the letters in its window under one simultaneous action of $G$. We must align these local representatives to recover one global orbit.

\sub{Four positions and three unnamed colors}
Let $G=S_3$ permute $\{A,B,C\}$ and allow every triple of positions. Each reply specifies which of its letters agree. Compare two words on the windows $124$ and $234$.
\[
\begin{array}{c|cc|c}
\text{Word}&124&234&\text{Do 1 and 3 agree?}\\ \hline
ABAB& A B B & B A B &\text{yes}\\
ABCB& A B B & B C B &\text{no}
\end{array}
\]
On $234$ the words $BAB$ and $BCB$ agree up to renaming. The overlap sees only $B$, whose stabilizer can exchange $A$ and $C$. Every pair of distinct triples has this defect after relabeling positions. Three distinct triples cover every pair and therefore suffice.

With feedback, read $123$ first. If possible, retain two differently colored positions and read them with $4$. A color matching neither must be the third. If the first three agree, retain any two and check whether $4$ joins their class. One reading always leaves a position free. Hence the optima are three fixed calls and two adaptive calls.

\sub{The cost of orientation in long words}
Let $H$ be the largest size of a set of letters each of which can be moved by a group element fixing all other letters in that set. For a fixed action on at least two letters and width $b\ge2$ with $b>2H$, let $Q_{d-1}(n)$ count optimal adaptive calls under $d-1$ substitutions. Put
\[
 \sigma(d)=b\lim_{n\to\infty} Q_{d-1}(n)/n-d.
\]
Problem P4 asks whether $d\,\sigma(d)$ always converges as $d$ grows. The length limit comes first.

\foot{\textbf{Volume IV}\enspace See \bk{26}{the overlap example}, \bk{251}{\S47} and \bk{29}{the order of limits}. The small example uses width three. The high-budget question \bk{2242}{P4} imposes a separate width hypothesis.}

\head{lines}{A distance measured by a cut}{10\quad RECONSTRUCTION FROM PROJECTIONS}
Let $C=\langle x\rangle$ be a line in $\mathbb F_q^n$, where $q>2$, $n\ge2$ and every $x_i$ is nonzero. A query on positions $i,j$ returns the projected line $\langle(x_i,x_j)\rangle$. Its information is the ratio $x_j/x_i$. Represent a fixed list by a multigraph $G$ with one edge for each call.

\sub{Minimum distance of the truthful records}
Compare two such lines with generators $x$ and $y$. Define $r_i=y_i/x_i$. The replies differ on an edge $ij$ exactly when $r_i\ne r_j$. If the lines are distinct, at least two values of $r_i$ occur. All edges leaving any one value class give disagreements. Thus the distance is at least the smallest cut size.

Conversely, multiply $x$ on one side of a minimum cut by $\lambda\in\mathbb F_q\setminus\{0,1\}$. The new line differs from the old one on precisely the crossing calls. Consequently
\[
 d_{\min}=\min_{\varnothing\ne S\subsetneq [n]}
          \#\{ij\in E(G): i\in S,\ j\notin S\},
\]
where each undirected crossing edge is counted once. In particular connectivity gives exact recovery from truthful replies. One may normalize the first entry and propagate ratios along a spanning tree.

\sub{Correcting one substitution on four positions}
One false reply requires distance three. Each singleton cut must contain at least three edges, so the degree sum forces at least six calls. Query all six pairs once. In the complete graph every cut has size $s(4-s)$, with $s$ the number of positions on one side. The minimum is three, attaining the bound.

Over the binary field the full-support prior leaves only one line. This is where the choice of a second nonzero multiplier matters.

\foot{\textbf{Volume V}\enspace This is the full-support pair case of \bk{549}{(85.2)}. Compare \bk{30}{the four-position calculation with a possible zero}. The support assumption affects both the graph and the required number of calls.}

\head{support}{When the support can shrink}{11\quad PARTITIONS AND TRIPLES}
Take $q>2$, $n\ge3$ and allow all lines with at least $L+1$ nonzero positions, $1\le L<n$. A fixed list now reads triples, returning the entire projected subspace on each. The zero subspace is a possible answer when the three positions vanish.

For each set $X$ of $L+1$ positions, split $X$ into nonempty parts $A,B$. Let $c(A,B)$ count the calls meeting both parts. A triple meeting one side twice still counts once. Repeated calls have separate labels.

\key{\textbf{The partition test.} The minimum distance of the truthful records equals $\min_{X,A,B} c(A,B)$. To tolerate $e$ substitutions and $u$ marked erasures, require every such count to be at least $\delta=2e+u+1$.}

\sub{Two generators give a partition}
For distinct lines take generators $x,y$. Group positions with $(x_i,y_i)\ne(0,0)$ by the direction of this column in $\mathbb F_q^2$. At least two directions occur, by independence. Merge the direction classes into two nonempty parts, then trim to $L+1$ positions keeping both parts. Every crossing triple contains two independent columns. Equal projected lines would force rank at most one.

Conversely, use the indicator of $X$ as one generator and multiply it on $B$ by a nonzero scalar different from one to obtain the second. Exactly the crossing triples distinguish these lines.

\sub{A necessary test in each link}
Fix position $i$. Make a graph on the other positions by replacing each call $\{i,j,k\}$ by the edge $jk$. For $A=\{i\}$ and $B=S$ the test becomes
\[
 |I_i(S)|\ge\delta\qquad (|S|=L),
\]
where $I_i(S)$ consists of the edges touching $S$. The other partitions must also be accounted for in a construction.

\foot{\textbf{Volume V}\enspace See \bk{549}{\S85, criterion (85.2)} and \bk{550}{its proof}. The calculation specializes the general test to lines. Each edge in a link remembers its original call label.}

\head{threshold}{Two scales for the same distance}{12\quad THE COST OF TRIPLE READINGS}
Among the lists on \atp{support} that guarantee distance $\delta$, minimize the mean number of calls containing a given pair. Each triple contributes to three pairs. If $F$ is the shortest list length, the optimum is $\mu_L=3F/\binom n2$. Write $\mu_L^{[3]}$ for the optimum under the extra requirement that every pair occur at least three times.

Fix $q>2$. Take $L\to\infty$, $L=o(n)$ and $\delta=2L-a_L$, with integral $a_L\to\infty$ and $a_L=o(L)$. All these sequences have $\delta/L\to2$. The cost still depends on the relative growth of the length and the deficit. Put
\[
 R_L=\frac{L\log 2}{(a_L+2)\log((n-1)/L)},\qquad
 f(c)=\frac{3(c-1)}{15c-7}.
\]

\sub{The two endpoints}
By Theorem 276.43 and the conclusion of Theorem 276.43b,
\[
 \mu_L\to3\iff\limsup R_L\le1,\qquad
 \mu_L\to16/5\iff R_L\to\infty.
\]
For example, choose $n=1+\lceil L\,2^{L/(c(a_L+2))}\rceil$ with $c>0$ fixed. Then $L=o(n)$ and $R_L\to c$. We can vary the ratio while leaving both $L$ and $\delta$ unchanged.

\sub{The intermediate levels}
For every integer $\ell\ge2$, if $\limsup R_L\le\ell$, the upper limit of $\mu_L^{[3]}$ is at most $3+f(\ell)$. Conversely, if $\liminf R_L\ge c$ for finite $c>1$, then $\liminf\mu_L\ge3+f(c)$, strictly so for nonintegral $c$. Thus
\[
 R_L\to\ell\in\{2,3,\ldots\}
 \quad\Longrightarrow\quad
 \mu_L,\ \mu_L^{[3]}\longrightarrow 3+f(\ell).
\]
Even without any imposed minimum multiplicity, lists attaining this limit use three and four readings on limiting fractions $1-f(\ell)$ and $f(\ell)$ of the pairs. All remaining pairs together contribute $o(n^2)$ incidences.

\foot{\textbf{Volume V}\enspace See \bk{2043}{Theorem 276.43}, \bk{2049}{Theorem 276.43b} and \bk{2055}{the endpoint argument}. The growing deficit is essential to this formulation. \bk{2243}{P5} also asks a separate question for fixed deficits.}

\head{branch}{Why the integer matters}{13\quad BRANCHING IN THE LINK GRAPHS}
In a link at $i$, the degree of $j$ counts the readings of the pair $\{i,j\}$. A walk arriving at a degree-three vertex has two ways forward if it cannot immediately reverse its last edge. Many short paths to common endpoints produce sets with too few incident edges for the test on \atp{support}.

\sub{Spacing the choices}
Call a pair high if assigned four readings and low if assigned three. In a link, forcing the walk to avoid vertices corresponding to high pairs can leave only one continuation. The construction spaces the branching choices $\ell$ steps apart. Each triple has to implement its assignments in all three links.

The proportions can be derived from the ideal pattern before rounding. Across all links, let $Y$ count low vertices with three low neighbors and $X$ those with two low neighbors and one high neighbor. In the prescribed pattern each path from one branch to the next has $\ell-1$ internal vertices. Counting the paths from both ends gives
\[
                         2X=3(\ell-1)Y .
\]
Normalize to $Y=8$ units. Then $X=12(\ell-1)$ and there are $(X+Y)/2=6\ell-2$ low pairs, since a pair contributes to two links. Each mixed triangle has two low sides and one high side, accounting for two of the $X$ incidences. A high pair supplies four sides. The high count $h$ and its fraction are therefore
\[
 h=\frac{X}{2\cdot4},\qquad
 \frac{h}{6\ell-2+h}=\frac{3(\ell-1)}{15\ell-7}.
\]

\sub{Why interpolation is delicate}
A lower bound must allow pairs read only twice. The proof deletes certain degree-two vertices and tracks how many vertices must be restored to lift a test. Near equality, almost all weighted lengths between successive branch points are integral. Favoring shorter edges then improves the walk bound strictly at a noninteger ratio.

At $R_L\to2$ the limit is $72/23$, with a limiting fraction $3/23$ of pairs read four times. At $R_L\to4/3$ the two bounds give
\[
 3+\frac1{13}<\liminf\mu_L\le\limsup\mu_L\le3+\frac3{23}.
\]
Even the existence of a limit here remains open.

\foot{\textbf{Volume V}\enspace The proof runs from \bk{2049}{weighted deletion} through \bk{2053}{the strict inequality} to \bk{2054}{triangle profiles} and \bk{2055}{repairs}. These counts explain the coefficient. Existence requires the simultaneous construction.}

\head{lists}{Two guesses on an ordered set}{14\quad SEARCH WITH A GROWING MENU}
Suppose $i$ is unknown in $\{1,\ldots,n\}$ and the questions have the form $i\le j$. At most $e$ replies may be false. The observer can adapt the cuts and wins by returning a list of at most two positions containing $i$. Write $Q_e(n,2)$ for the optimal worst depth. The conflict in the opening example has returned. Three surviving positions are enough to defeat the observer.

\sub{A necessary count}
Pad every path of a successful tree to length $t$, ignoring the additional answers. For a fixed position, each set of lie times of size at most $e$ determines one transcript. Conversely the position and the transcript recover the queried cuts and hence the lie times. At most two positions can use a given transcript, so
\[
 n\sum_{j=0}^{\min(e,t)}\binom tj\ \le\ 2^{t+1}.
\]
Call the least such $t$ the counting bound $T_2(n,e)$. For $n=8$ and $e=1$ the inequality fails at four calls and holds at five. Whether a tree fits a given count also depends on which cuts it may ask.

\sub{When is the count close?}
With $n\ge3$, $e\ge1$ and $L=\log_2 n$, \bk{1501}{Corollary 186.2} bounds $Q_e(n,2)-T_2(n,e)$ by an absolute constant throughout $L/e\ge0.573834$. At a fixed limiting ratio $L/e\to\rho\ge0.573834$ with $e\to\infty$, the same result gives
\[
 \frac{Q_e(n,2)}{e}\longrightarrow\frac{1}{v},
 \qquad 1-H_2(v)=\rho v,\quad 0<v<\tfrac12 ,
\]
where $H_2(v)=-v\log_2v-(1-v)\log_2(1-v)$. The constant displayed above is a sufficient numerical cutoff. The low-rate problem remains in \bk{2243}{P6}.

\foot{\textbf{Order matters}\enspace See \bk{1498}{Theorem 186.1} and \bk{1501}{Corollary 186.2}. The menu now grows with $n$. A remainder bounded in terms of the menu, as on \atp{slope}, may grow as well.}

\head{metric}{How long can a pair survive?}{15\quad METRIC PENALTIES}
A substitution was a binary event. Now a reply can be a little wrong or very wrong. On a finite alphabet each available query $a$ specifies a metric $d_a$. The observer chooses the query and a duration $t$. The adversary distributes total mass $t$ among reported letters $z$. Mass $s$ at $z$ costs the candidate $i$ an amount $s\,d_a(i,z)$ of its remaining reserve.

A candidate stays viable at reserve zero and disappears below zero. The observer wants at most one viable candidate and minimizes the worst total duration, taking an infimum. Splitting a unit of reply time is permitted. In both games a candidate survives at zero reserve. With divisible time the infimum may fail to be attained, unlike the finite minimum on \atp{slope}.

\sub{The pair calculation}
For two candidates $i,j$ with reserves $x,y\ge0$, put $D=\max_a d_a(i,j)>0$. Their optimal time is
\[
                              V_{ij}(x,y)=\frac{x+y}{D}.
\]
A maximizing query charges the two reserves together at rate at least $D$ for every reply, by the triangle inequality. Any duration strictly larger than the quotient removes at least one candidate.

For the reverse bound the adversary reports only $i$ and $j$. A report of $j$ charges only $i$, at rate at most $D$, and conversely. It can assign up to $x/D$ units of time to $j$ and $y/D$ to $i$, using those allowances successively even if the observer changes queries. Both candidates survive at the displayed time.

\key{All pair costs determine the entrywise maximum of the distance tables. They do not record which entries attained their maxima in the same table. That missing information has a measurable price on three candidates.}

\foot{\textbf{Divisible experiments}\enspace See \ov{7}{the overview, p.~7} and the triple comparison in \bk{1754}{\S244}. The argument uses a common alphabet on which the candidate letters themselves are available replies.}

\head{inverse}{Identical pairs, different triples}{16\quad AN INVERSE PROBLEM}
Keep the experiment on \atp{metric}. Use the alphabet $\{1,2,3\}$ and finite menus of ultrametrics, so each distance is bounded by the larger of the other two in every triangle. Prescribe the maxima of the three distances, in order $12,13,23$, as $(p,1,1)$ with $0<p\le1$. Write $x,y,z$ for the nonnegative reserves. Put
\[
 P=(x+y)/p,\quad \lambda=\min(1,1/p-1),\quad
 A=\max\{P,x+z,y+z\},
\]
\[
 B=\max\{P,P+z-\lambda\min(x,y)\}.
\]
At this one reserve vector, \bk{1754}{Theorem 244.1} gives the set of all attainable infimal costs. It is $\{A\}$ if $A=B$ and $[A,B)$ otherwise. Every included value can be realized with at most two queries.

\sub{Two readings of the formula}
Take $x=y=z=1$. With $p=1$ each pair can be separated in any time greater than two. A single equilateral metric achieves the triple value two. Indeed, any unit of time consumes at least one unit from each pair in total. The triple price can nevertheless be any value in $[2,3)$ across menus with those same pair maxima.
\begin{center}
\begin{tikzpicture}[x=3.45cm,y=.80cm,font=\small]
\draw[rulecol] (1.8,0)--(4.27,0);
\foreach \x in {2,3,4}{\draw[slate](\x,.075)--(\x,-.075)node[below]{$\x$};}
\draw[blue,line width=1.7pt](2,1.35)--(3,1.35);
\fill[blue](2,1.35)circle(2.4pt);\draw[blue,fill=white,line width=1pt](3,1.35)circle(2.6pt);
\fill[accent](4,.56)circle(2.6pt);
\node[anchor=east]at(1.75,1.35){$p=1$};\node[anchor=east]at(1.75,.56){$p=1/2$};
\end{tikzpicture}
\end{center}
With $p=1/2$ the first pair alone costs four and $B=4$. Now the pair data force the triple value. The price interval has collapsed.

In both calculations the reserve vector was fixed before choosing a menu. If several prices are observed at different reserve vectors, the same menu has to realize all of them. Fitting them separately discards a consistency condition.

\foot{\textbf{Inverse direction}\enspace \bk{1754}{(244.1)} and \bk{1796}{\S255}. See also \bk{1826}{Theorem 262.1} and \bk{2244}{P9} for the problem of excluding smaller menus by a finite number of evaluations.}

\head{transport}{What if every local optimum is known?}{17\quad TRANSPORT AND APPROXIMATION}
Let $\mu_1,\ldots,\mu_N$ be probability measures on $[0,1]^d$. Write $W_2^2$ for minimum mean squared Euclidean distance over couplings. The least error of a common estimate is the radius $r=\inf_\nu\max_i W_2(\nu,\mu_i)$. Let $r_k$ be the largest radius of a subfamily of size at most $k$.

A richer record $\mathcal O_k$ gives the following function on each labeled subfamily $I$, $|I|\le k$, for every set of nonnegative weights,
\[
  w\longmapsto
   \min_{X_i\sim\mu_i,\ i\in I}\mathbb E
       \sum_{\substack{i<j\\i,j\in I}}w_{ij}|X_i-X_j|^2 .
\]
The variables must live on a common probability space. Unit weight on one edge and zero elsewhere reveals $W_2^2(\mu_i,\mu_j)$ for that edge. With all edges positive, equality to the weighted sum of separate minima tests whether one joint law realizes them all.

\sub{Two different losses}
For fixed $d\ge3$ and $k\ge2$, \bk{854}{Theorem 106.1} gives the sharp suprema over finite families of unrestricted size, with positive denominators,
\[
 \sup_{\boldsymbol\mu}\frac{r}{r_k}=\sqrt{\frac{2k}{k-1}},
 \qquad
 \sup_{\mathcal O_k(\boldsymbol\mu)=\mathcal O_k(\boldsymbol\nu)}
 \frac{r(\boldsymbol\mu)}{r(\boldsymbol\nu)}=\sqrt{2}.
\]
The first number drops from $2$ at $k=2$ toward $\sqrt2$. In the second comparison even the complete collection of small weighted optima can hide a factor approaching $\sqrt2$. For $k\ge N$, write $J(w)$ for the displayed minimum on the whole family. The \bk{856}{weighted variance identity} recovers the radius exactly,
\[
 r^2=\max_{\substack{p_i\ge0\\\sum_i p_i=1}} J\big((p_i p_j)_{i<j}\big).
\]

\sub{How accurately can a reader report the radius?}
If radii with a common record have infimum $a>0$ and supremum $b$, reporting $\sqrt{ab}$ equalizes the two extreme multiplicative errors. No estimate improves on $\sqrt{b/a}$, by taking limits at the two ends. Thus the worst optimal factor for positive radii is $2^{1/4}$. An estimate required always to be an upper bound instead costs $\sqrt2$ in the worst case.

\foot{\textbf{Local and global couplings}\enspace See \bk{853}{\S106, pp.~853--855} and \bk{856}{(106.3)}. The extremal families may depend on $k$. No single finite family exhibits the loss for arbitrarily large $k$.}

\head{select}{Choosing one answer continuously}{18\quad EXACT FEASIBILITY}
Suppose every parameter $s$ in a compact metric space $K$ permits an answer $z(s)\in\mathbb R^d$. Requiring continuity connects the choices at different parameters. On $K=\{0\}\cup\{1/n:n\ge1\}$ force the scalar answer to be $(-1)^n$ at $1/n$ and allow the whole interval $[-1,1]$ at zero. Every fiber is nonempty and the graph is closed. There is no continuous answer.

\sub{What counts as a local test?}
For $d\ge1$ take finitely many constraints $z(s)\in F_i(s)$, where each value is closed and convex. A test keeps a subset of the indices $i$ and demands one continuous solution for those indices on \emph{all} of $K$. How many indices suffice to reveal any failure?

For nonempty $K$, let $K^{(0)}=K$ and obtain $K^{(j+1)}$ by keeping accumulation points of $K^{(j)}$. Write $b=\sup\{j:K^{(j)}\ne\varnothing\}$ over finite $j$. By \bk{1185}{Theorem 116.3} the exact uniform test size is
\[
 \max\left\{\prod_{i=1}^r(1+a_i):
   \sum_{i=1}^r a_i=d,\quad a_i\in\mathbb Z_{>0},\quad r\le b+1\right\}.
\]
The last restriction disappears at infinite depth. At a fixed parameter and refinement stage, deleting one set at a time from a minimal infeasible family of $k$ convex sets gives $k$ affinely independent points. Later stages work in slices transverse to those $k-1$ directions. Dimension costs add across stages while the numbers of original labels can multiply.

\sub{Three dimensions}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Ylll@{}}
\toprule
\textbf{Parameter space}&\textbf{Depth}&\textbf{Partition}&\textbf{Test size}\\\midrule
Finite nonempty space&$0$&$3$&$4$\\
Convergent sequence and limit&$1$&$2+1$&$6$\\
At least two derivative steps survive&$\ge2$&$1+1+1$&$8$\\
\bottomrule
\end{tabularx}\par\endgroup

Balancing two unequal parts increases the product whenever they differ by at least two. Splitting a part larger than one increases it again whenever another part is allowed. At depth at least $d-1$ this gives $2^d$.

\foot{\textbf{Scope}\enspace \bk{1177}{\S116}, \bk{1186}{(116.15)} and \bk{1190}{Theorem 116.4}. The number counts retained constraints. It places no bound on the number of parameter values an observer would need to inspect.}

\head{problems}{Which information is still missing?}{19\quad OPEN PROBLEMS}
A useful test of a theory of reconstruction is whether it predicts the cost before an optimal strategy has been found. A formula for one example leaves a larger question. Which features of the observation system determine that formula across a whole class?

\sub{Can rational query prices give an irrational rate?}
The unit-price formula on \atp{slope} takes a maximum over finitely many rational programs. Different prices can invalidate the argument that gives that formula. \bk{2242}{P2} asks if the limiting adaptive price must still be rational for any fixed finite separating menu with positive rational costs and ordinary substitutions. A proof would have to cover the possibility of switching between questions repeatedly as the reserves change. The mixed example on \atp{mix} has only two relevant lines.

\sub{Which patterns of overlap can actually coexist?}
For the triple problem on \atp{threshold}, a natural first target in \bk{2243}{P5} is a sequence with $R_L\to4/3$. The existing lower and upper bounds leave a positive gap. Interpolating a fractional branching rate misses the strict lower bound. A sharper construction must coordinate the links at all three ends of each call. The existence of a common limit at this ratio is itself a question.

\sub{How much evidence rules out a smaller menu?}
For a finite ultrametric menu on three candidates, take pair maxima $(p,1,1)$ with $0<p<1$. Suppose a cost function cannot be reproduced by any menu with those maxima and at most $Q$ rows. \bk{2244}{P9} asks whether a number of evaluations depending only on $Q$ can exclude every such menu, with a common positive margin allowed to depend on the instance. The convex case admits a linear bound. The question includes nonconvex costs.

\key{These questions test three possible explanations of cost. Can finitely many choices determine the limiting rate? Can all local patterns be realized together? Can finitely many observations rule out every smaller menu?}

\foot{\textbf{Status}\enspace These are questions left by version 54. The complete \bk{2242}{problem register, pp.~2242--2244}, also treats orientation costs, list search, metric gradients, transport and exact extension.}

\head{atlas}{Where to find the proofs}{20\quad SOURCE GUIDE}
The complete edition keeps the original order of 285 sections. The nine reading volumes group them by subject. Consequently, two consecutive sections can appear in different volumes. The links in the center column below open the relevant pages of the complete book. The Roman numerals open the reading volumes.

\begingroup\smalltab\renewcommand{\arraystretch}{1.56}
\begin{tabularx}{\linewidth}{@{}lYp{.34\linewidth}l@{}}
\toprule
\textbf{Vol.}&\textbf{Main question}&\textbf{Entry points in the book}&\textbf{Here}\\\midrule
\vol{01}{1}{I}&When may a record be accepted?&\bk{100}{Common answers}, \bk{127}{sampling}&\atp{stop}, \atp{sample}\\
\vol{02}{1}{II}&What is the price of feedback?&\bk{429}{Weighted costs}, \bk{1203}{finite formula}, \bk{1212}{mixed prices}&\atp{price}--9\\
\vol{03}{1}{III}&Can a projection implement a test?&\bk{366}{Explicit lists}, \bk{1969}{finite menus}&\atp{realize}\\
\vol{04}{1}{IV}&Can local frames be aligned?&\bk{251}{Height}, \bk{843}{approximation}, \bk{849}{orientation}&\atp{orbits}\\
\vol{05}{1}{V}&How many windows are necessary?&\bk{549}{Cuts}, \bk{2049}{integer ratios}, \bk{2053}{strict lower bound}&\atp{lines}--14\\
\vol{06}{1}{VI}&How much can a list save?&\bk{1498}{Path bounds}, \bk{1501}{counting error}&\atp{lists}\\
\vol{07}{1}{VII}&Which menus fit these costs?&\bk{1754}{Triple range}, \bk{1826}{exclusion}, \bk{1861}{gradients}&\atp{metric}--17\\
\vol{08}{1}{VIII}&Do local optima fix a radius?&\bk{854}{Two constants}, \bk{856}{weighted variance}&\atp{transport}\\
\vol{09}{1}{IX}&When is a continuous answer possible?&\bk{1185}{Depth}, \bk{1190}{fixed graphs}, \bk{2221}{oscillation}&\atp{select}\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{How to check a statement}
The \gd{2}{reading guide} lists the first page of each section in both layouts. For instance \bk{2049}{Theorem 276.43b} starts on page 2049 of the book and \vol{05}{385}{page 385 of Volume V}. Page numbers count the PDF cover. A citation should include the version, the statement number and the PDF used.

The \bk{2245}{paper concordance} connects individual preprints to the book. A correspondence identifies related arguments. Check hypotheses and numbering in the version being cited. The \bk{2248}{guide to \S276} explains which finite constructions enter the asymptotic bounds.

\foot{\textbf{Short route}\enspace The \ov{2}{nine-page theory overview} starts from the color example. The \href{\site}{edition archive} gives the volume files and section finder. The questions on the preceding page use the book's P-numbers.}

\head{reading}{Related work and references}{21\quad LITERATURE AND SCOPE}
\sub{Three points of comparison}
For a fixed list, the candidate records are words, and Hamming distance controls the number of substitutions that can be corrected \cite{Hamming}. In \S73 of \cite{O} the coordinates of those words must themselves be bought from a prescribed menu. A decision tree can buy different coordinates on different branches. The independent-bit game of Dhagat, G\'acs and Winkler \cite[Theorem~4 of the linked report]{DGW} is a model case for the lower bound on \atp{erase}.

For a family of probability laws, the quadratic Wasserstein barycenter minimizes a weighted average of squared distances \cite{AC}. The radius on \atp{transport} minimizes the largest distance. Joint couplings matter in both problems. Here we ask what the optimal values for small groups of labels say about an extremum on the entire family.

Finiteness principles for Lipschitz selections \cite{FS} relate local selections to the size of a global Lipschitz bound. On \atp{select} the tests vary the retained constraint labels and require exact feasibility. Continuity is imposed over the same parameter space in every test. Those quantifiers explain the role of accumulation depth.

\sub{References}
\begingroup\fontsize{10.5}{13.3}\selectfont
\renewcommand{\section}[2]{}
\endgroup

\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT was used extensively to organize and draft this survey, develop and check examples and deductions, and prepare the figures and \LaTeX{} source. Proof sketches refer to the full arguments in \cite{O}. No independent verification of all nine volumes or claim of priority is intended.}
\label{lastpage}
\end{document}